\documentclass[11pt,letterpaper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[margin=1.11in,top=1in,bottom=1.04in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{newtxtext}
\usepackage{amsmath,amsthm,newtxmath}
\usepackage{microtype,booktabs,xcolor,fancyhdr}
\usepackage[numbers,sort&compress]{natbib}
\definecolor{ink}{HTML}{005B68}
\usepackage[colorlinks=true,urlcolor=ink,citecolor=ink,linkcolor=ink,
 pdftitle={The value of early replies for continuous queries},
 pdfauthor={Joshua Nunley},pdfkeywords={distributed computation, high resolution, interaction, bilinear maps, attention}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\R}{\mathbb R}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\codim}{codim}
\newcommand{\cE}{\mathcal E}
\newcommand{\op}{\mathrm{op}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\E}{\mathbb E}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\eps}{\varepsilon}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}

\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[1]
\title{\vspace{-3em}\LARGE\bfseries The value of early replies for continuous queries}
\author{Joshua Nunley}
\date{\small 21 December 2026\vspace{-1em}}
\begin{document}
\maketitle
\begin{abstract}
A client knows a query, a server holds a bank of parameters, and the client wants their joint function. When does it suffice, at every relative bit price, to send the bank or to send the query and return the answer? For analytic functions on fixed boxes we give an exact test using the rank of the bank derivative together with its variations along query subspaces. Allowing unrestricted interaction changes one quantifier in this test. For analytic functions, any fixed cap on the number of early reply bits leaves the late-reply test unchanged. The lower bounds apply to arbitrary measurable randomized protocols under a density floor. For definable functions with three continuous derivatives the late-reply test uses weighted chains of subspaces. One example saves half a bit per bit of accuracy with a single early bit. For every bilinear map we determine the error up to constant factors at all request and reply budgets. One exchange suffices. For scalar two-position softmax attention in two query dimensions we determine the error at every early allowance. As the batch grows from one to four queries, feedback can help, cease to help, help again and finally lose its value.
\end{abstract}
\noindent{\small OpenAI Codex developed proofs and drafted this paper under the author's direction. Section~\ref{sec:scope} gives the verification scope and limits.}

\section{Who should speak first?}

A client has a point $q$ in the plane and wants the number
\[
                 v+u\,\sigma(a^\top q),\qquad \sigma(t)=(1+e^{-t})^{-1}.
\]
The server knows $v,u$ and the two coordinates of $a$. This is the output of softmax attention on two positions, written using a key difference and a value difference. Several queries can use the same four numbers. Suppose the server can spend some of its reply bits before the last request bit. How much does that help?

\begin{table}[ht]
\centering
\caption{Optimal root error of order $2^{-\alpha n}$ for a batch of $L$ planar queries at a common two-position bank. The client has $Ln$ bits, the server $8n$ bits in total. The early allowance comes out of the $8n$. Larger $\alpha$ is better. Theorem~\ref{th:two} gives all budgets.}\label{tab:return}
\begin{tabular}{@{}lccc@{}}
\toprule
Queries & Late replies only & Up to $2n$ early bits & Gain in $\alpha$\\
\midrule
1 & $5/2$ & $11/4$ & $1/4$\\
2 & $9/4$ & $9/4$ & $0$\\
3 & $17/8$ & $9/4$ & $1/8$\\
4 or more & $2$ & $2$ & $0$\\
\bottomrule
\end{tabular}
\end{table}

One query benefits from a rough key. It tells the client which direction needs more bits. At two queries a simple grid and a late reply suffice. At three, a rough key helps the client describe an infinitesimal bank change invisible to all three answers. At four, the answers can identify the entire bank locally.

\clearpage
\lead{A general question.}
Let the desired answer be $F(x,w)$, where $x\in\R^s$ is the query and $w\in\R^d$ the bank. One can always send the bank. Alternatively the client can send the query and receive the answer. We ask when the cheaper of these two strategies is optimal to leading order for \emph{every} fixed relative price of the two directions. This is distinct from asking whether early replies help. Even when both strategies are suboptimal, a single exchange can capture the entire benefit of better coding.

We answer the price question by a test on $F$ alone. For analytic $F$, moving a single existential quantifier in the test accounts for early replies. For more general targets a whole chain of nested query subspaces can matter. The proof combines sampling on arbitrary transcript sets with a volume estimate for graphs of normalized derivatives. We then give a complete budget law for bilinear functions using a different code, in which the client describes a moving subspace of the bank. The last part works out the attention example, including the separate roles of batch size and logit scale.

\subsection{Model and conventions}\label{sec:model}

Both inputs range over fixed compact rectangular boxes with nonempty interiors. The joint probability law on their product dominates a positive multiple of Lebesgue measure there. It may have additional singular mass. All dimensions are fixed, $s,d\ge1$, and errors use Euclidean norms. Throughout, $\log$ means $\log_2$.

At each internal node of a finite binary tree a designated party sends one bit using its input, the transcript and its available randomness. The client predicts the answer at a leaf using the same information. All maps are measurable. Public and private seeds have joint law independent of the inputs. Budgets are worst case over paths and seeds. The client sends at most $b$ request bits, the server at most $m$ reply bits, with at most $e$ of the replies preceding the \emph{last} request bit. A path without a request has early count zero. Thus $e=0$ means late replies only and $e=m$ permits arbitrary interaction. Write
\[
     B=2^b,\qquad M=2^m,\qquad E=2^e,\qquad 0\le e\le m.
\]
The server retains the original bank. We charge every input-dependent field, with no charge for local computation, codebook size or latency.

Write $\cE$ for the infimum root mean squared error, $\big(\E\norm{F-\widehat F}^2\big)^{1/2}$. Our upper bounds hold uniformly in the inputs. In $\lesssim$ and $\asymp$ constants are independent of the budgets, and may depend on the function, dimensions, boxes and density floor. At a fixed price $\lambda>0$, cost is $m+\lambda b$, measured in reply bits. Accuracy $\ell$ means root error at most $2^{-\ell}$. An additive constant in the accuracy corresponds to a constant factor in error.

\section{A rank test for the two simple strategies}\label{sec:criterion}

Suppose first that $F$ is real analytic on a neighborhood of the product box. Write
\[
         J(x,w)=\partial_w F(x,w),\qquad k=\max_{x,w}\rank J(x,w),\qquad c=d-k .
\]
All input witnesses and rank extrema use interiors. For a subspace $V\le\R^s$ stack $J$ with $D_vJ$ for $v$ running through any basis of $V$. Here $D_v$ differentiates in the query variable. Write $r(x,w,V)$ for the rank of this stack. Its kernel consists of infinitesimal changes to the bank that preserve the answer and its slopes in $V$.

If $k=0$ the client can compute the answer locally. If $k=d$, then $\cE\asymp M^{-1/d}$ even with unlimited interaction, by the value bound below. Suppose $0<k<d$. Consider the inequality
\begin{equation}\label{eq:test}
              r(x,w,V)\ \ge\ k+(c/s)\dim V .
\end{equation}
\begin{itemize}
\item With arbitrary interaction the test requires some $(x,w)$ for which \eqref{eq:test} holds for every $V$.
\item With late replies only it requires some $x$ for which, for every $V$, there exists a $w$ satisfying \eqref{eq:test}.
\end{itemize}

\begin{theorem}[Analytic criterion]\label{th:test}
In either timing model the following are equivalent.
\begin{enumerate}
\item The corresponding rank test passes.
\item At all budgets in that model,
\begin{equation}\label{eq:rate}
            \cE\asymp \max\big\{ M^{-1/k}, (B^{-c/s}/M)^{1/d}\big\}.
\end{equation}
\item At every fixed price $\lambda>0$, the minimum cost of accuracy $\ell$ is
\begin{equation}\label{eq:price}
                 \min\{d,k+\lambda s\}\ell+O(1).
\end{equation}
\end{enumerate}
If the test fails, there is a strict saving in the leading cost on an open interval containing $c/s$. It can be obtained by a single request and reply in the late model, or by adding at most one preview in the interactive model.
\end{theorem}

A passing interactive test implies \eqref{eq:rate} for every early allowance. If only the late test passes, early replies can improve root error by an unbounded factor, but the early allowance must grow. Section~\ref{sec:fixedcap} treats a fixed cap and contrasts it with any positive fraction of the reply budget. For example take $F(x,v,u)=v+u x_1+u^2x_2$. The slope of an invisible change with unit $u$ component is $(1,2u)$. For each $u$ there is a line perpendicular to this vector. For each line almost every $u$ avoids perpendicularity. Section~\ref{sec:bilinear} gives examples where both tests fail and the timings still tie.

\subsection{When the witnessing banks differ}

More generally, assume $F$ is $C^3$ and definable on a neighborhood of the boxes in a fixed o-minimal expansion of the real field. Definability allows real parameters. This includes semialgebraic maps and all the analytic functions above, by restricting to slightly larger compact boxes and using restricted analytic functions \citep{denef,coste}. In particular it includes piecewise polynomial targets with three continuous derivatives. The regularity assumptions concern the target alone.

Take an ordered orthonormal basis of the query space, with prefix spaces $V_i$, $0\le i\le s$. Thus $V_0=0$. Write $r_i=r(x,w,V_i)$ and let $\gamma=(\gamma_0,\ldots,\gamma_s)$ be any probability vector.
\begin{theorem}[Weighted criterion]\label{th:weighted}
For these targets Theorem~\ref{th:test} holds unchanged for arbitrary interaction. For late replies replace the test by the following requirement. There exists $x$ such that for every frame and every $\gamma$ some bank $w$ satisfies
\begin{equation}\label{eq:weighted}
              \sum_{i=0}^s\gamma_i r_i \ \ge\
              \sum_{i=0}^s\gamma_i(k+c i/s).
\end{equation}
\end{theorem}

For analytic $F$ the late test of Theorem~\ref{th:test} implies \eqref{eq:weighted}. At the witnessing $x$ and a fixed frame, for each prefix a minor witnessing its maximum rank is nonzero almost everywhere in $w$ by real analyticity. These finitely many conditions hold simultaneously. The reverse implication follows by concentrating weight on a single prefix. Section~\ref{sec:branches} shows why the weights are necessary for the larger class.

\lead{Price bounds behind the tests.}
At any price $\lambda\ge0$ put
\begin{align}
 P(\lambda)&=\max_{x,w}\min_{V\le\R^s}
             \{r(x,w,V)+\lambda(s-\dim V)\},\label{eq:p}\\
 P_0(\lambda)&=\max_x\min_{\text{frame},\,\gamma}\max_w
             \sum_{i=0}^s\gamma_i\{r_i+\lambda(s-i)\}.\label{eq:p0}
\end{align}
Only finitely many integer rank profiles occur, hence also finitely many sets of attainable profiles as $x$ and the frame vary. For each such set the inner optimization over weights minimizes a continuous piecewise linear function on a simplex. Thus all displayed extrema are attained. In the analytic case $P_0$ simplifies to $\max_x\min_V\{\max_w r(x,w,V)+\lambda(s-\dim V)\}$.

\begin{theorem}[Fixed price lower bound]\label{th:price}
In the setting of Theorem~\ref{th:weighted}, accuracy $\ell$ requires
\[
              m+\lambda b\ \ge\ p\ell-O_\lambda(1),
\]
where $p=P(\lambda)$ under arbitrary interaction and $p=P_0(\lambda)$ for late replies.
\end{theorem}

At price zero both numbers equal $k$. At price $c/s$ the corresponding test passes precisely when the number is $d$. These two bounds give the lower half of \eqref{eq:rate}. Conversely \eqref{eq:rate} implies the lower half of \eqref{eq:price} by interpolating the inequalities $m\ge k\ell-O(1)$ and $m+(c/s)b\ge d\ell-O(1)$ and using $b\ge0$. We prove Theorem~\ref{th:price} in Sections~\ref{sec:volume}--\ref{sec:priceproof}. Section~\ref{sec:saving} proves the upper bounds and the strict saving under failure, completing both criteria.

\section{From conversations to local geometry}\label{sec:volume}

We develop tools used both for the price bound and for the finer timing bounds in attention. A protocol can partition the query space into highly disconnected sets. We will never need a ball inside a transcript set.

\subsection{Two volume estimates}

We use two basic consequences of o-minimal cell decomposition \citep[Chs.~2--3]{coste}. In any fixed definable family the numbers of connected components of the fibers are uniformly bounded. A finite family of $C^1$ definable maps or domains, with arbitrary real parameters, is allowed. For a square map, restrict a point fiber to where the Jacobian is nonsingular. Each such point is isolated by local inversion, so the number of such points is bounded uniformly. Thus the area formula \citep[\S3.2.3]{federer} gives
\begin{equation}\label{eq:area}
       \int_D |\det DG|\ \lesssim\ |Y|
       \quad\text{if }G(D)\subset Y
\end{equation}
for arbitrary measurable $D,Y$, even if only $G$ and its ambient domain are definable. The reverse image-volume estimate $|G(D)|\le\int_D|\det DG|$ needs no multiplicity bound. All uses are on bounded sets with maps smooth on neighborhoods, or on restrictions of such sets. We also use these facts with unused variables fixed and then integrate over them.

\begin{lemma}[Rectangular grids]\label{lem:grid}
For a compact set $S\subset\R^a$ in a fixed definable family there is a translated rectangular grid of widths $u_i>0$ for which the number of occupied boxes is at most
\[
               C\sum_{I\subset\{1,\ldots,a\}}
                 \vol_{|I|}(\pi_I S)\prod_{i\in I}u_i^{-1}.
\]
Here $\pi_I$ is coordinate projection and the empty term may be taken as one.
\end{lemma}
\begin{proof}
Use closed boxes. A box meeting $S$ either has a boundary face meeting $S$ or contains a component of $S$. Apply the same observation within each face to the intersection with its affine span. At any level the incidence multiplicity between a face and its immediate parents is bounded. By the component bound, each coordinate grid flat meeting $S$ can thus be charged only a bounded total number of times, including the whole space. Translate the grid uniformly over a period. For flats fixing coordinates in $I$, the expected number meeting $S$ is the projection volume divided by the product of the corresponding widths, by integration over the shifts. Take a shift no worse than average. This is a form of the component-counting argument in metric entropy estimates \citep{vit}.
\end{proof}

In particular $F(x,\cdot)$ has an $\eps$-net of size $O(\eps^{-k})$ in its image, uniformly over queries, for $0<\eps\le1$. Its image has dimension at most $k$ by definable stratification. More explicitly, on the open locus of locally constant derivative rank the constant rank theorem applies. On the lower dimensional remainder, decompose into finitely many smooth definable cells and repeat with the restricted derivative, whose rank is still at most $k$. The same recursion covers the boundary. Thus projections to more than $k$ coordinates have zero volume. Apply Lemma~\ref{lem:grid}.

\subsection{Paying for exceptional banks}

For a lower bound restrict to any smaller product of open boxes and normalize Lebesgue measure on each to probability measures $\mu,\nu$. Smooth invertible separate changes of coordinates with bounded Jacobians and inverses on these boxes are also allowed. The density floor absorbs the constant loss. Fix the seeds. Every transcript leaf is a product $A\times C$, by induction on the bits \citep{rough}. Put $z=\mu(A)$ and $V=\nu(C)$, with the dependence on the leaf understood.

\begin{lemma}[Early replies]\label{lem:early}
Summing over leaves gives $\sum zV=1$, $\sum z\le M$, $\sum V\le B$. Assign each query side $A$ an exceptional set $D(A)$ of banks of measure at most $\beta$. Then
\[
                \sum z\,\nu(C\cap D(A))\le E\beta .
\]
\end{lemma}
\begin{proof}
At a request the query side splits, and at a reply the bank side splits. This gives the first three claims by induction, starting at any node with bounds scaled by the corresponding side measures there. For the last claim, at a node with $j$ early bits remaining the bound for the subtree is $2^j\mu(A)\beta$. At a request add the bounds for its children. At a reply with $j>0$ we may allow $j-1$ early bits in each child, even on continuations that make no further request. At a reply with $j=0$ no subsequent request is possible. All remaining leaves have the very same query side, and their bank sides partition $C$. Their contribution is exactly $\mu(A)\nu(C\cap D(A))$. This also handles a path with no request.
\end{proof}

Consequently leaves with $z<\zeta/B$ or $V<\zeta/M$ cost at most $2\zeta$ in mass. If on the remaining query sides the exceptional measure is at most $(1-\xi)/E$ for some fixed $\xi>0$, take $\zeta<\xi/4$ and use empty exceptions on the small query sides. The remaining leaves have total nonexceptional mass at least $\xi/2$. Those with at least fraction $\xi/4$ nonexceptional in their bank sides have total mass at least $\xi/4$.

\subsection{A sampled minor pays for accuracy}\label{sec:sampling}

Draw a fixed number $N$ of queries independently from the normalized restriction of $\mu$ to a positive side $A$. Stack their bank derivatives. A successful list at $w$ exhibits, for some $1\le j\le d$, a $j$-row, $j$-column minor of magnitude at least $h_j>0$. We may restrict the allowed choices of size or columns.

\begin{lemma}[One rectangle]\label{lem:area}
If on at least a fixed positive fraction of $C$ the success probability is at least $1/2$, then the conditional root error $R$ on $A\times C$ satisfies $R^j\gtrsim V h_j$ for some allowed $j$.
\end{lemma}
\begin{proof}
Take the bank uniformly on $C$ independently of the list. With fixed positive probability success occurs and all predictions are within $C_1R$ of their answers, by Markov's inequality applied to the sum of squared errors and a sufficiently large fixed $C_1$. Fix a list and then a choice of minor retaining a constant fraction of $C$. At those queries the predictions are fixed for the whole leaf. The selected answer coordinates lie in a box of side $O(R)$. Apply \eqref{eq:area} in the indicated bank coordinates and integrate over the unused ones. This gives the assertion. The same proof with a positive upper bound for $R$ tending to zero excludes zero error.
\end{proof}

Taking one query and a fixed nonzero $k$-minor on small boxes gives the \emph{value bound} $\cE\gtrsim M^{-1/k}$ whenever $k>0$, by Lemmas~\ref{lem:early} and~\ref{lem:area} and averaging over seeds. In general, call the banks with success probability below $1/2$ bad. These sets are measurable by integration.

\subsection{Finding a common change of query coordinates}

We give the normalization argument in detail. Fix a bounded number of bad banks. At each, choose a bounded number of column sets of allowed sizes $j$, on each of which the rows of $J$ span $\R^j$ on \emph{every} positive-measure query subset of the smaller query box. The list length $N$ in the test may be fixed in advance using only the bounds on these numbers and the dimensions.

\begin{lemma}[Common graph]\label{lem:graph}
At a subset of $A$ of relative measure at least $1/2$ there is, at each query, a common invertible linear map $T$ with
\[
             \norm T_{\op}\le1,\qquad |\det T|\gtrsim z
\]
such that, for every listed bank and column set, every $j$-minor on those columns formed from rows of $J$ and $D_{Tv}J$, $\norm v\le1$, is $O(h_j)$. If each row depends on just one of disjoint query blocks, $T$ can be taken block diagonal.
\end{lemma}
\begin{proof}
Consider a column set at one bank. Almost surely $j$ independent query draws suffice to span the columns with their rows. Any proper current span misses at least one row at almost every next draw. Among the rows from $N$ draws take a basis matrix $H$ maximizing absolute determinant. Every sampled row $y$ has all entries of $yH^{-1}$ bounded by one, by replacing a row of the basis.

Fix a small constant $\kappa>0$. Except with probability $O(N^j)(1-\kappa)^{N-j}$, the same bounds on all rows hold on at least fraction $1-\kappa$ of $A$. Indeed, for each proposed basis condition on the at most $j$ draws supplying it. If its bounds miss more than fraction $\kappa$, the other draws all obey them with probability at most $(1-\kappa)^{N-j}$. Sum over choices. Take $\kappa$ so the total excluded fraction for all normalizations is at most $1/4$, and then $N$ so each failure probability is below $1/2$. At a bad bank we may therefore fix such a basis with $|\det H|<h_j$ for each column set, using separate samples if needed.

Form the graph map $\Psi$ whose coordinates are the query and all entries of all normalized rows. Its range over the common retained subset is bounded. Its volume expansion
\[
         g=\sqrt{\det(D\Psi^\top D\Psi)}
\]
is at most the sum of the absolute values of the square maximal minors by Cauchy--Binet. The integral there of each absolute minor is bounded by \eqref{eq:area} applied to the corresponding coordinate projection of the graph map. Arbitrary matrices $H^{-1}$ are real parameters of a single definable family. Consequently on at least half of $A$ we have $g\lesssim1/z$. There take $T=(D\Psi^\top D\Psi)^{-1/2}$. The identity block in $\Psi$ makes $T$ a contraction, $|\det T|=1/g$, and $D\Psi\,T$ has orthonormal columns. The normalized rows and the required derivatives are bounded. Undoing their common normalization on a column set multiplies each determinant by $\det H$. Dependence on disjoint blocks makes the Gram matrix block diagonal.
\end{proof}

One sufficient condition for the span hypothesis will be useful. If on the selected columns a stack of rows and first query derivatives always has full column rank on the box, the rows cannot all annihilate a fixed nonzero vector on a set of positive measure. At each common zero some component applied to that vector has nonzero gradient. The implicit function theorem and a countable cover give a null set. This argument works for smooth targets even if some individual rows vanish on open sets.

\section{Proof of the fixed price bound}\label{sec:priceproof}

Fix $\lambda\ge0$ and the appropriate $p>0$ in Theorem~\ref{th:price}. Write
\[
       L=(m+\lambda b)/p,\qquad \eta=2^{-L}.
\]
It suffices to prove $\cE\gtrsim\eta$. Bounded $m$ follows from the value bound, so we may assume $m$ exceeds a suitable constant.

\lead{Uniform choices for all weights.}
In the interactive case choose a maximizing $(x_*,w_*)$ in \eqref{eq:p}. At a fixed frame take independent value rows, and extend them greedily with rows from each new direction to span each prefix. For every prefix of positive rank choose columns giving a nonsingular square minor on the rows retained so far. These finitely many determinants stay bounded away from zero in a neighborhood of the frame and the input. Take a finite cover of the compact frame space and shrink the input boxes once. Each frame now belongs to a neighborhood with fixed selections valid throughout the smaller boxes. Their original counts $r_i$ obey $r_i+\lambda(s-i)\ge p$.

For late replies take $x_*$ maximizing \eqref{eq:p0}. At each frame choose a bank for \emph{every distinct attainable rank profile} there at $x_*$. The number needed is at most $(d+1)^{s+1}$. For each such bank make the greedy choices above and take an open bank subbox on which the minors persist. Use a common neighborhood of the frame and query for this finite list. Again take a finite frame cover and shrink the query box once, keeping the full bank box. For every neighborhood in this cover and every probability vector $\gamma$ some original profile in its list satisfies
\begin{equation}\label{eq:pass}
                \sum_{i=0}^s \gamma_i\{r_i+\lambda(s-i)\}\ge p .
\end{equation}
Indeed this holds at the frame defining the neighborhood, and we kept all its profiles. Only persistence of the \emph{selected} minors is needed nearby. This avoids a compactness argument that would require strict slack in \eqref{eq:pass}.

\lead{One graph.}
Use all sizes in the sampling test with thresholds
\[
                    h_j=c_1 M\eta^j,\qquad 1\le j\le d .
\]
Fix a query side of relative volume $z\ge\zeta/B$. In the interactive case suppose there is a bad bank and use it for all neighborhoods. In the late case choose $\xi>0$ smaller than the least relative measure of the finitely many bank subboxes. Suppose bad banks have relative volume greater than $1-\xi$. Then select one bad bank in \emph{each} of the subboxes. In either case Lemma~\ref{lem:graph} applies to all the selected columns at these banks, by the span observation after its proof. Use a common $T$ from that lemma.

\lead{From lengths to weights.}
Let $\sigma_1\ge\cdots\ge\sigma_s>0$ be the singular values of $T$, and use the corresponding left singular vectors as the frame. Put
\[
     a_0=L,\qquad a_i=\max\{0,L+\log\sigma_i\}\ (1\le i\le s),\qquad
     a_{s+1}=0,\qquad \gamma_i=(a_i-a_{i+1})/L .
\]
These weights form a probability vector. In a covering neighborhood of this frame take a profile satisfying \eqref{eq:pass} and its selected bank. With $u_0=r_0$, $u_i=r_i-r_{i-1}$ for $i\ge1$, summation by parts gives
\begin{align}
 \sum_{i=0}^s u_i a_i
     &= L\sum_{i=0}^s\gamma_i r_i
       \ \ge\ pL-\lambda\sum_{i=1}^s (L-a_i) \nonumber\\
     &\ge pL-\lambda\log(1/|\det T|)\ \ge\ m-O(1).
       \label{eq:parts}
\end{align}
Use $|\det T|\gtrsim z\ge\zeta/B$ in the last step. Keep the selected rows through the last positive $a_i$, say $j$ rows. For sufficiently large $m$, \eqref{eq:parts} ensures $j>0$ even if there were no value rows. Apply $T$ to the matching right singular vectors. Each retained derivative row from direction $i$ acquires a factor $\sigma_i$. On the selected columns the transformed determinant has magnitude at least
\[
             c_2\prod_{\substack{i\ge1\\a_i>0}}\sigma_i^{u_i}
                = c_2\eta^j 2^{\sum_i u_i a_i}
                \ \gtrsim\ M\eta^j .
\]
This contradicts the common graph bound for $c_1$ small, chosen after $\zeta$ and the cover. Thus there are no bad banks in the interactive case, and the bad measure is at most $1-\xi$ in the late case. Use Lemma~\ref{lem:early} with $\zeta<\xi/4$ (take $\xi=1$ in the first case). On leaves of fixed positive total mass Lemma~\ref{lem:area} gives $R^j\gtrsim V M\eta^j\gtrsim\eta^j$. Integrating and averaging over seeds proves Theorem~\ref{th:price}. \hfill$\square$

\section{Coding at and below the simple price}\label{sec:saving}

\lead{Integer budgets.}
We count alphabet sizes up to fixed factors. For one request followed by one reply, $O(B)$ and $O(M)$ choices suffice if the claimed rate changes only by constant factors on reducing both budgets by fixed numbers of bits. Reserve those bits before choosing the code. With an initial preview of nominal size $P\le E$, we require $O(P)$ choices for it and a \emph{per-preview, per-request} bound $O(M/P)$ for the final reply. Fixed length fields then cost at most $\log P+O(1)$ early bits and $m+O(1)$ total reply bits. Reserve enough bits in $e,m,b$ to cover the ceilings and constants, decreasing $e$ further if necessary to keep $e\le m$. When $e$ is bounded we specify a version without a preview. Bounded request and reply budgets will be handled separately.

\subsection{Two strategies and the budgets between them}

Sending $w$ on an $\eps$-grid costs $d\log(1/\eps)+O(1)$ bits. Sending $x$ on such a grid and returning an answer at the grid point costs $s\log(1/\eps)+O(1)$ and $k\log(1/\eps)+O(1)$ bits by the image bound after Lemma~\ref{lem:grid}. These give the upper half of \eqref{eq:price}.

For separate budgets take $\eps$ equal to the right side of \eqref{eq:rate}. Request a grid center $x_0$ at mesh $l=B^{-1/s}$. When $\eps\ge l$ return the answer there to mesh $\eps$. Otherwise return a bank representative $\widehat w$ at mesh $\eps/l$ and the answer at $x_0$ to mesh $\eps$ within the known $O(\eps/l)$ neighborhood of $F(x_0,\widehat w)$. In that neighborhood the same grid proof gives $O(l^{-k})$ choices, since each projection to $j\le k$ coordinates has volume $O((\eps/l)^j)$ and the restricted family remains definable. Total reply size is $O((l/\eps)^d l^{-k})=O(M)$. Correct the received answer by
\[
                    F(x,\widehat w)-F(x_0,\widehat w).
\]
The error from the correction is $O(l\norm{w-\widehat w})=O(\eps)$ by bounded mixed derivatives. For bounded $b$ send only the bank, and for bounded $m$ use a constant. This proves the universal upper bound.

\subsection{Turning a failed test into a saving}

Suppose the relevant test fails. At every $x$ in the late case one can choose a frame and weights for which, \emph{simultaneously for every bank},
\begin{equation}\label{eq:fail}
             \sum_{i=0}^s \gamma_i(r_i+(c/s)(s-i))\le d-g
\end{equation}
with $g>0$ fixed, by \eqref{eq:p0} and attainment. Under arbitrary interaction one can make the choice separately at each $(x,w)$, by \eqref{eq:p}, using a single violating prefix. These choices will only be needed at finitely many interior representatives.

\lead{A scale for each direction.}
Take
\[
 \alpha=\frac{1}{s(s+c+1)},\quad t_*=\frac1s-\alpha,\quad
 \beta=\frac{1-\alpha\sum_{i=0}^s(s-i)\gamma_i}{s},\quad
 t_0=0,\quad t_{i+1}-t_i=\Delta_i=\alpha\gamma_i+\beta\,\mathbf1_{\{i=0\}} .
\]
Then $\sum_{i=1}^s t_i=1$, $t_1\ge t_*$, $t_{s+1}-t_1\le\alpha$, and $t_{s+1}\le1/s+\alpha\le2t_*$. Define
\[
   l=B^{-t_*},\qquad l_i=B^{-t_i}\ (1\le i\le s),\qquad
   h=B^{-t_{s+1}},\qquad
   \eta=\min\{\alpha g,\,1/(s+c+1)\}>0.
\]
Here $\alpha\le 1/(3s)$. The coarse scale $l$ is independent of the frame and weights. We have $l^2\le h\le l_i\le l$. We aim for error $O(\eps)$ where
\begin{equation}\label{eq:save}
         \eps=(B^{-c/s-\eta}/M)^{1/d},\qquad M\ge B^{4d/s}.
\end{equation}
In particular $\eps\le h^2$ since $2t_{s+1}\le4/s$.

In the interactive case preview a bank grid point $\bar w$ at mesh $l$ using $O(l^{-d})$ choices. The request starts with a query grid point $\bar x$ at mesh $l$. At the coarse representatives fix a violating frame and weights as above. For late replies use $\bar x$ alone. Refine the query in that frame to widths $l_i$, using $O(\prod_i l/l_i)=O(B l^s)$ additional choices per coarse cell. Thus the entire request has $O(B)$ choices. Fix an actual query $x_0$ in each nonempty refined cell. Compatible queries differ from it by $O(l_i)$ along frame direction $v_i$.

\lead{The local determinant estimate.}
Partition each available bank region into cubes of width $R=\eps/h\le h$, allowing edge pieces. Choose an interior representative $w_0$ for each piece (assign boundary points to adjacent pieces). For late replies set $\bar w=w_0$ in what follows. Form the matrix with $d$ columns and row blocks
\begin{equation}\label{eq:layers}
        J(x_0,w_0),\qquad l_i D_{v_i}J(\bar x,\bar w)\ (1\le i\le s),
        \qquad h I_d .
\end{equation}
We claim every $d$-row determinant is $O(B^{-c/s-\eta})$.

Expand each selected center row as a row of $J(\bar x,\bar w)$ plus a perturbation $O(l)$. In a nonzero term with $j$ perturbations charge these $j$ rows an extra exponent $j t_*$. All derivative and identity rows carry exponents $t_i$ and $t_{s+1}$ respectively. The ranks $r_i$ below are taken at the coarse point. If $r_0<k$, at least $d-r_0\ge c+1$ rows cost at least $t_*$ each. This suffices since $(c+1)t_*=c/s+1/(s+c+1)$.

Suppose $r_0=k$. Discard determinants with more than $k$ center rows before expanding, since the actual center rank is at most $k$ even on the boundary. Let $n_i$ count all center rows, including the perturbations, and the derivative rows through block $i$. Independence in a nonzero term implies $n_0\le k$ and $n_i\le r_i+j$. The total exponent is
\begin{align*}
      j t_*+\sum_{i=0}^s(d-n_i)\Delta_i
        &\ge j(t_*-\alpha)+\sum_{i=0}^s(d-r_i)\Delta_i\\
        &\ge \beta c+\alpha\sum_{i=0}^s\gamma_i(d-r_i)
         \ \ge\ c/s+\alpha g ,
\end{align*}
by \eqref{eq:fail}. This proves the claim without any lower bound on a singular value.

\lead{Covering each piece.}
Choose a largest absolute $d$-row minor and let $H$ consist of its rows. Every row in \eqref{eq:layers} is a linear combination of them with coefficients bounded by one. In particular $\norm{H^{-1}}_{\op}\lesssim h^{-1}$. Quantize $H(w-w_0)$ to mesh $\eps$. The number of occupied cells is at most
\[
              C|\det H|R^d\eps^{-d}\ \lesssim\
                  B^{-c/s-\eta}R^d\eps^{-d}.
\]
Indeed their union lies in the image under $H$ of a box of width $O(R+\eps/h)=O(R)$. Use a bank representative in the indicated cell. All choices concern finite families of cells and may be fixed in advance.

For two banks in one cell all rows of \eqref{eq:layers} applied to their difference are $O(\eps)$. Expand in the bank about $w_0$ and in the query about $x_0$. Replacing the query derivatives of $J$ by their coarse evaluations incurs $O(l^2R)$, including the Taylor remainder, by $C^3$ regularity. The bank remainder is $O(R^2)$. Both are $O(\eps)$, so the client can evaluate at its true query with error $O(\eps)$.

There are $O((l/R)^d)$ pieces per preview, or $O(R^{-d})$ pieces without a preview. Thus the final reply has $O(Ml^d)$ choices per preview in the interactive case and $O(M)$ choices in the late case, by \eqref{eq:save}. This count is uniform even as the weights and $R$ change with the request. The preview fits $E\ge B^{d/s}$ for sufficiently large $B$.

For analytic targets the original single-subspace tests give an explicit saving. A failing rank misses the threshold by at least $1/s$ by integrality. Under late timing a failing subspace at each query works against every bank. Thus in either model take $g=1/s$ and $\eta=1/[s^2(s+c+1)]$.

At $m=\lceil 4db/s\rceil$ the code attains accuracy $(m+(c/s+\eta)b)/d-O(1)$ with only constant bit overhead. At price $c/s$ this is a strict improvement per bit of accuracy over $d$. Varying the integer $b$ covers all large accuracies up to additive constants, and continuity in price preserves a strict improvement on an open interval. This completes the proofs of Theorems~\ref{th:test} and~\ref{th:weighted}. \hfill$\square$

\subsection{A fixed number of early bits}\label{sec:fixedcap}

An early reply can steer the choice of query directions. For an analytic target, each fixed frame admits the required minors on almost the entire bank box. We can afford to discard a sufficiently small exceptional set even after the protocol has used a bounded number of bits to select the frame.

\lead{Corollary.}
Suppose $F$ is real analytic as in Theorem~\ref{th:test} and $0<k<d$. Fix an integer $e_0\ge0$. Under the restriction $e\le\min\{e_0,m\}$, the late rank test passes if and only if \eqref{eq:rate} holds uniformly over these budgets. Equivalently, the minimum cost under this restriction obeys \eqref{eq:price} at every fixed positive price. More generally, whether or not the test passes, accuracy $\ell$ requires
\[
       m+\lambda b\ \ge\ P_0(\lambda)\ell-O_{\lambda,e_0}(1)
       \qquad(\lambda\ge0).
\]
Constants may depend on $e_0$. The cases $k=0$ and $k=d$ were settled without any timing restriction in Section~\ref{sec:criterion}.

\begin{proof}
Fix $\lambda\ge0$, set $p=P_0(\lambda)$ and take a maximizing $x_*$ in \eqref{eq:p0}. The bound is trivial for $p=0$. Use the notation of Section~\ref{sec:priceproof} for $p>0$, in particular $L=(m+\lambda b)/p$ and $\eta=2^{-L}$. Fix $\zeta=1/16$ and $\delta>0$ with $2^{e_0}\delta<1/8$.

\lead{Keeping most banks for each frame.}
At $x_*$ and any fixed frame, all the prefix ranks attain their respective maxima simultaneously at almost every bank. Indeed, for each positive maximum a witnessing minor is a nonzero analytic function on the connected open bank box. At one simultaneous maximizer choose nested independent rows greedily as in Section~\ref{sec:priceproof}, and choose columns giving a nonvanishing minor for each positive prefix rank. Each of these particular determinants is again nonzero almost everywhere as a function of the bank. Removing a thin boundary strip and sufficiently small absolute sublevel sets gives a compact bank set of relative measure greater than $1-\delta$ on which all the selected determinants are bounded away from zero in magnitude.

By continuity the bounds persist, with a possible constant loss, for the whole compact set in a neighborhood of the frame and of $x_*$. Take a finite frame cover, shrink the query box once and take the least of the resulting positive lower bounds. Keep the full bank box. Each cover member has its own compact set. Its original maximal profile satisfies \eqref{eq:pass} for every weight vector by \eqref{eq:p0}. We only use persistence of its chosen minors, even when some ranks increase.

\lead{Controlling the exceptional mass.}
Write $z=\mu(A)$ and $V=\nu(C)$ for the relative side measures of a transcript leaf $A\times C$. Fix the sample count in Lemma~\ref{lem:graph} for one bank per cover member and at most $s+1$ column sets per bank. Use all sizes with thresholds $h_j=c_1M\eta^j$, choosing $c_1>0$ sufficiently small after the cover and sample count are fixed. For a query side $A$ with $z\ge\zeta/B$, suppose the bad banks have relative measure greater than $\delta$. They then meet every retained compact set. Choose one bad bank in each, with all its selected column sets. Each relevant stack has full column rank throughout the smaller query box, so the span observation following Lemma~\ref{lem:graph} applies.

That lemma gives a common $T$ for the entire list. Only now take a cover member containing its left singular frame. Use that member's bank and original profile in \eqref{eq:parts}. For sufficiently large $m$ the rows through the last positive $a_i$ have positive count $j$. As in Section~\ref{sec:priceproof}, the corresponding transformed minor has magnitude $\gtrsim M\eta^j$, contradicting the common upper bound $O(c_1M\eta^j)$. Bounded $m$ is covered by the value bound.

For large $m$, therefore, the bad set for each such $A$ has measure at most $\delta$. Use this set in Lemma~\ref{lem:early}, with empty exceptions on smaller query sides. Discarding leaves with $z<\zeta/B$ or $V<\zeta/M$ costs at most $2\zeta$ in mass. Discarding those with more than half their bank side exceptional costs at most $2E\delta$. More than $5/8$ of the mass remains. There Lemma~\ref{lem:area} gives $R^j\gtrsim V M\eta^j\gtrsim\eta^j$ for some $1\le j\le d$. The density floor and averaging over seeds give $\cE\gtrsim\eta$.

When the late test passes, prices zero and $c/s$ now give the two lower bounds in \eqref{eq:rate}, and the late codes still apply. Interpolation gives \eqref{eq:price} as before. If the test fails, the strict saving at $c/s$ already uses $e=0$, ruling out both laws.
\end{proof}

\lead{A positive fraction of the replies.}
Suppose the late test passes and the interactive test fails. Fix $0<\theta\le1$ and choose $K>\max\{4d/s,d/(s\theta)\}$. For $m=\lceil Kb\rceil$ and $e=\lfloor\theta m\rfloor$ the strict inequalities leave room for the fixed bit overheads in \eqref{eq:save}. Writing $\eta$ now for the positive saving exponent there, the attainable accuracy is at least $(K+c/s+\eta)b/d-O(1)$. Rounding $b$ up to reach accuracy $\ell$ gives cost at price $c/s$ at most
\[
       \frac{d(K+c/s)}{K+c/s+\eta}\,\ell+O(1).
\]
The coefficient is strictly below $d$. The fixed-cap bounds give no uniform estimate as $e_0$ grows, and this comparison does not determine the tradeoff for unbounded sublinear allowances.

\section{One early bit changes the leading cost}\label{sec:branches}

Here is a reason to keep the order of choices in \eqref{eq:p0}. On $[-1,1]^2\times[-1,1]^4$, with $w=(v_1,v_2,u_1,u_2)$ and $z_+=\max(z,0)$, take
\begin{equation}\label{eq:branch}
  F(x,w)=v+(v_1)_+^4 x_2 (u_1,u_2)+(-v_1)_+^4 x_1(u_1,0).
\end{equation}
This $C^3$ semialgebraic target has $s=k=c=2$. For every $x$ each single subspace passes the analytic late inequality with some bank. Yet at equal prices the late cost is $(7/2)\ell+O(1)$, compared with the simple price $4\ell+O(1)$. One early bit reduces the cost further to $3\ell+O(1)$.

\begin{proposition}\label{prop:branch}
For \eqref{eq:branch} the budget laws are
\[
 -\log\cE=
 \begin{cases}
   \min\{m/2,(3m+2b)/10,(m+2b)/4\}+O(1),&e=0,\\
   \min\{m/2,(m+2b)/4\}+O(1),&e\ge1 .
 \end{cases}
\]
\end{proposition}
\begin{proof}
First take a frame starting on the $x_1$ axis. On the positive and negative branches of $v_1$ the profiles are bounded respectively by
\[
                 A=(2,2,4),\qquad D=(2,3,3).
\]
Indeed the first branch ignores $x_1$, and the second ignores $u_2$ and has only one varying output slope. Both bounds are attained at $u=0$ with $v_1$ strictly on the indicated side. At $v_1=0$ both extra terms and their bank derivatives vanish. If the first frame direction has a nonzero $x_2$ component the positive branch attains $(2,4,4)$. This proves the assertion about single subspaces. But for the first frame, putting half the weight on the line and half on the plane gives at most $3$, below the required $7/2$.

At price $2/3$, use $A$ with weight $1/3$ and $D$ with weight $2/3$. The convex combination of profiles is $(2,8/3,10/3)$. Adding the request charges gives $10/3$ at every prefix. Thus for any $\gamma$ some bank gives at least $10/3$ in \eqref{eq:p0}, also for the other frames where the first profile only improves. At price $2$ the positive branch alone certifies $4$ in \eqref{eq:p}. The value bound and Theorem~\ref{th:price} give all the asserted lower bounds on error.

For the late code use $b_1,b_2$ request bits on the two coordinates, rounded down and capped at $\ell$. Return the two center answers at precision $2^{-\ell}$ and a branch tag. The remaining correction is linear in a single coordinate difference. Send its bounded coefficient or coefficients to precision $2^{b_i-\ell}$. The reply costs, up to constants,
\[
              2\ell+\max\{2(\ell-b_2),\ell-b_1\}.
\]
For $b\le\ell/2$ take $(b_1,b_2)=(0,b)$. For $\ell/2\le b\le2\ell$ take $((2b-\ell)/3,(b+\ell)/3)$, and above that take $(\ell,\ell)$. This realizes the first law. With an early tag request just the active coordinate to $\min(b,\ell)$ bits, costing at most $2\ell+2(\ell-b)_++O(1)$ reply bits. If there is no request, send the tag late. Bounded budgets use the conventions of Section~\ref{sec:saving}. Minimizing the sum of the two budgets gives the stated equal-price costs, attained at $(b,m)/\ell=(1/2,3)$ and $(1,2)$ respectively up to rounding.
\end{proof}

\lead{Smoothness at the switch.}
The same example can be made $C^\infty$. Replace both occurrences of $z_+^4$ by $\exp(-1/z)$ for $z>0$ and zero otherwise, evaluated at the same signed inputs. Every derivative from the right tends to zero at the origin, since it is the exponential times a polynomial in $1/z$. This function is definable in the real exponential field, which is o-minimal by Wilkie's theorem \citep[p.~67]{coste}. The proof uses only the nonzero coefficient on each active branch, its uniform upper bound, and vanishing with its first derivative at the switch. All profiles and rates persist.

\section{One exchange suffices for every bilinear map}\label{sec:bilinear}

For a linear matrix pencil
\[
         J(x)=A_0+A(x),\qquad F(x,w)=J(x)w,
\]
take any constant matrix $A_0$ and linear map $A$ into matrices of the same shape. Assume $J$ is not identically zero. This includes simultaneous computation of any list of bilinear forms and allows a linear term in the bank. Any known query-only term can be added locally.

For a bank subspace $U$ put
\[
 V(U)=\{v\in\R^s:A(v)U=0\},\qquad
 a(U)=\codim V(U),\qquad c(U)=d-\dim U.
\]
Thus $a(U)$ measures how many query directions can detect changes in $U$ through a slope. Put
\[
          f_x(\lambda)=\min_{U\le\ker J(x)}
             \{c(U)+\lambda a(U)\},\qquad
          f(\lambda)=\max_x f_x(\lambda).
\]

\begin{theorem}[Bilinear budget law]\label{th:bilinear}
At every early allowance,
\begin{equation}\label{eq:bilin}
        -\log\cE=\inf_{\lambda\ge0}
                         \frac{m+\lambda b}{f(\lambda)}+O(1).
\end{equation}
A single request followed by one reply achieves this order. For every fixed positive $\lambda$ the optimal cost of accuracy $\ell$ is $f(\lambda)\ell+O(1)$.
\end{theorem}

The difficulty for the code is that an optimal $U$ can depend on the actual query. Thinking of $U$ as an arbitrary point in a Grassmannian overestimates the cost of communicating it.

\subsection{The subspace formula}

At a point of a general smooth target let $A_i$ be the linear map taking $u\in\ker J$ to the query gradient of $(Ju)_i$, keeping $u$ fixed in the differentiation. For $U\le\ker J$ put $G(U)=\sum_i A_i U$. Then
\begin{equation}\label{eq:subspace}
 \min_V\{r(x,w,V)+\lambda(s-\dim V)\}
         =\min_{U\le\ker J}\{d-\dim U+\lambda\dim G(U)\}.
\end{equation}
Indeed take $U$ the kernel of the stack on the left, or take $V=G(U)^\perp$ on the right. In the pencil case the maps extend to the entire bank space independently of $x,w$, and $G(U)=V(U)^\perp$. Thus $f=P$. Theorem~\ref{th:price} gives the converse in \eqref{eq:bilin}. One need only test zero and the finitely many positive intersections of lines $c+\lambda a$ with integer $0\le c\le d$, $0\le a\le s$. Between intersections their order is fixed and the ratio in \eqref{eq:bilin} is monotone or constant. Eventually $f$ is constant, since $U=0$ is available. Also $f(0)=k>0$.

For subspaces $U,W$, $G(U+W)=G(U)+G(W)$ and $G(U\cap W)\subset G(U)\cap G(W)$. Consequently $a$ is increasing and submodular. If $U,W$ minimize at prices $0\le\lambda\le\lambda'$ respectively at the same query, then $U+W$ minimizes at $\lambda$ and $U\cap W$ at $\lambda'$. Indeed
\[
  \lambda a(U+W)+\lambda' a(U\cap W)\le \lambda a(U)+\lambda'a(W),
\]
and the sum of the two $c$ terms is unchanged. At a price strictly between intersections all minimizers have the same dimensions, so the sum property implies uniqueness. The unique subspaces shrink as price increases.

\lead{A common generic optimum.}
We give an algebraic argument that $f_x=f$ simultaneously for all prices on a dense open semialgebraic set $\Omega$ of interior queries. Over $\mathbb C$ use the same minimization, writing $a=\dim G(U)$ with complex linear maps. At a real query and any price there is a unique largest complex minimizing subspace, by the sum property and finite dimension. It is invariant under conjugation, hence spanned by its real vectors by taking real and imaginary parts. Its real form has the same dimension and image dimension. Thus the real and complex minima agree.

For fixed integers $u,a$, existence of a complex $u$-plane $U$ in $\ker J(x)$ with $\dim G(U)\le a$ is Zariski closed in the complex query. Indeed impose $J(x)U=0$ and $A_i U\subset W$ for every $i$, with $W$ a complex $a$-plane. These are closed incidence conditions in the product with two Grassmannians, as seen in their usual matrix charts. The projection is closed because the Grassmannians are projective \citep{stacks}. Remove the real traces of the finitely many proper closed loci. Each has empty interior since a polynomial vanishing on a real open box is identically zero. The remaining queries share exactly the same feasible dimension bounds, a subset of the bounds at any other query. Minimizing with nonnegative prices proves the assertion.

\subsection{Sending a moving subspace}

Choose one positive price in each open interval of the line arrangement, including the last unbounded one. For such a price denote the unique optimizer on $\Omega$ by $U(x)$. The orthogonal projector $P_{U(x)}$ is a semialgebraic function of $x$ by real quantifier elimination, since feasibility, dimensions and optimality are expressible with polynomial tests. If $y\in(x+V(U(x)))\cap\Omega$, then
\[
          J(y)U(x)=0,\qquad U(y)=U(x).
\]
The first equality follows by linearity of the pencil increment and the second by equality of the minima and uniqueness. Each nonempty fiber therefore contains a relatively open piece of an affine space of dimension $s-a$. The semialgebraic dimension formula for fibers \citep[Thm.~3.18]{coste} bounds the dimension of the projector image by $a$.

Take two such prices in increasing order. Write $U_1\supseteq U_2$, $V_1\subseteq V_2$, $a_1\ge a_2$, $c_1\le c_2$ for their subspaces and dimension pairs. The pair of projectors is constant along the same pieces of $x+V_1$. Consequently its image has dimension at most $a_1$, while the second projector alone has image dimension at most $a_2$. These bounds persist on taking the compact closure of the image, since taking semialgebraic closure preserves dimension and projection of the closure lies in the closure of the projection.

For $0<\eps\le\rho\le1$ use Lemma~\ref{lem:grid} on the pairs, with widths $\rho$ and $\eps$ for the two blocks. A projection using $i$ first and $j$ second entries has zero volume unless $i+j\le a_1$ and $j\le a_2$. Thus the number of cells is
\[
                      O(\rho^{-(a_1-a_2)}\eps^{-a_2}).
\]
In each occupied cell choose a nested pair $U'_1\supseteq U'_2$ from the closure. For every query the client can request a pair satisfying
\begin{equation}\label{eq:pair}
                \norm{J(x)P_{U'_1}}_{\op}\lesssim\rho,\qquad
                \norm{J(x)P_{U'_2}}_{\op}\lesssim\eps.
\end{equation}
This follows on $\Omega$ from the cover, and elsewhere by a limit using the finite list. The first passing pair in a fixed ordering gives a measurable rule.

The server returns the projection of $w$ onto $(U'_1)^\perp$ at mesh $\eps$ and onto $U'_1\cap(U'_2)^\perp$ at mesh $\eps/\rho$. It omits the $U'_2$ component. The two estimates \eqref{eq:pair} give $O(\eps)$ error. Writing $\eps=2^{-\ell}$ and $\rho=2^{-\theta\ell}$, $0\le\theta\le1$, we obtain, up to additive constants,
\[
                 (b,m)=\ell\{\theta(a_1,c_1)+(1-\theta)(a_2,c_2)\}.
\]
In particular the reply length is $\ell c_1+(1-\theta)\ell(c_2-c_1)$.

The lower convex boundary of the feasible dimension pairs with free disposal of bits is given by the consecutive exposed points and the segments joining them. Indeed each supporting inequality with nonnegative normal is $m+\lambda b\ge f(\lambda)$ at unit accuracy, together with $b\ge0$ since the last point has $a=0$. The code realizes the entire boundary. Reserving fixed overhead in both budgets changes \eqref{eq:bilin} by $O(1)$ by the finite price list. For bounded $b$ use the last point with no request, projecting off the common kernel of $A_0$ and all $A(v)$. For bounded $m$ use a constant. This proves Theorem~\ref{th:bilinear}. \hfill$\square$

\subsection{A shared matrix}

Take $F(Q,W)=WQ$, where $W$ is $t$ by $S$ and $Q$ is $S$ by $L$. For $L\ge S$ the value rank is $tS$. For $L<S$ and full column rank $Q$, let $g$ be the dimension of the joint row span of the matrices in $U$. It is at most $S-L$, $\dim U\le tg$, and $a(U)=Lg$. Both endpoints $g=0,S-L$ attain equality in the dimension bound. Therefore
\[
    f(\lambda)=\min\{tS,tL+\lambda L(S-L)\},\qquad
    \cE\asymp \max\{M^{-1/(tL)},(B^{-t/L}/M)^{1/(tS)}\}.
\]
This gives the promised example where both simple strategies can be beaten without feedback. The slope $L(S-L)$ prices the query span, compared with $SL$ for the whole query.

If $W$ is symmetric, $d=S(S+1)/2$ and $\dim U\le g(g+1)/2$ since the range must also lie in the joint row span. Again both endpoints are attainable and concavity of the objective lower bound in $g$ gives
\[
        f(\lambda)=\min\{d,d-(S-L)(S-L+1)/2+\lambda L(S-L)\}.
\]
For instance the transition price changes from $S/L$ for a general square matrix to $(S-L+1)/(2L)$ for a symmetric one.

\section{When feedback returns in attention}\label{sec:attention}

Consider a common bank with relative key $a\in\R^2$ and two scalar value parameters $v,u$. For queries $q_i\in\R^2$ the client wants
\[
                 F_i=v+u\,\sigma(a^\top q_i),\qquad 1\le i\le L.
\]
We keep $b$ as the request budget for the \emph{whole} batch. The law has the density floor of Section~\ref{sec:model} in the indicated coordinates.

\begin{theorem}[Two positions]\label{th:two}
For each fixed batch size $L$ the optimal root errors have the following orders, uniformly in $b,m,e$.
\begin{align*}
 L=1\quad &\max\{M^{-1}, (B M)^{-1/3}, (B^2\min(E,B) M)^{-1/4}\},\\
 L=2\quad &\max\{M^{-1/2}, (B^{1/2} M)^{-1/4}\},\\
 L=3\quad &\max\{M^{-1/3}, (H/M)^{1/4},(\delta/M^3)^{1/11}\},\\
 L\ge4\quad &M^{-1/4},
\end{align*}
where in the third line
\[
               \delta=B^{-1/3},\qquad H=\max\{\delta,\delta^{1/2} E^{-1/4}\}.
\]
At most one preview, one request and one final reply suffice.
\end{theorem}

Substitution gives Table~\ref{tab:return}. For example with three queries, $B=2^{3n}$ gives $\delta=2^{-n}$. The two allowances give $H=2^{-n/2}$ and $2^{-n}$. The middle term controls in both cases since the competing exponents are $8/3$ and $25/11$ per $n$. The $1/11$ power is needed at other budgets. For instance with $b=3n$, $m=4n$, $e=2n$ it gives $13/11$, below both $4/3$ and $5/4$.

\subsection{A rank calculation with formal exponentials}\label{sec:formal}

In the tests below we differentiate \emph{before} making formal substitutions. A nonzero rational test in the entries of the free queries, relative keys, values and formal symbols $s_{ij}$ remains generically nonzero upon setting $s_{ij}=\exp(a_j^\top q_i)$ for distinct pairs involving nonreference keys. To see this, clear denominators and collect exponential monomials. Distinct monomials have distinct bilinear exponents, since each pair has its own monomial in the free coordinates. On a generic ray scaling all coordinates, the exponents are distinct multiples of the squared ray parameter and the nonzero polynomial coefficients stay nonzero as polynomials on the ray. The fastest exponential prevents an identity. Apply this also to denominators. Nonzero real analytic functions on the ambient connected space cannot vanish on an open box, so finitely many such tests hold together somewhere in any given open product. Fixed public logit offsets merely multiply exponentials by positive constants.

For two positions set $s_i=\exp(a^\top q_i)$, $p_i=\sigma(a^\top q_i)$, $P_i=p_i(1-p_i)$. The bank derivative rows are $(1,p_i,u P_i q_i^\top)$. For $u\ne0$, division by $P_i$ and invertible column changes give the simpler rows
\begin{equation}\label{eq:rows}
            A_i=(1+s_i^{-1},\,1+s_i,\,q_i^\top).
\end{equation}
Indeed the two value entries after division are the sum of the first two displayed entries and the second entry. With four queries these rows generically have rank four. Formally choose distinct $s_i$, take the first two queries zero and the next two the coordinate vectors. This proves the last line of Theorem~\ref{th:two} by the value bound.

\subsection{A matched batch in arbitrary dimensions}\label{sec:matched}

Take $N+1$ positions, $N\ge1$, with values $v_j\in\R^t$ and keys $a_j\in\R^r$, $a_0=0$. Each of $N+1$ queries sees a fixed nonempty set $S_i$ of positions. Its answer is $\sum_{j\in S_i}p_{ij}v_j$ with weights proportional to $\exp(a_j^\top q_i)$ there. A query is active if $|S_i|\ge2$. Let $P$ count the active queries. Call a choice of $N$ active queries a tree choice if each can be assigned an edge joining two of its visible positions so that these edges form a spanning tree.

\begin{theorem}[Matched batch]\label{th:matched}
Suppose the queries can be assigned distinct visible positions. Suppose also that there is a distribution on tree choices under which each active query is included with probability $N/P$. With $k=(N+1)t$ and $d=k+Nr$, at every early allowance
\[
               \cE\asymp\max\{M^{-1/k},(B^{-N/P}/M)^{1/d}\}.
\]
\end{theorem}

For full attention omit a uniformly chosen query and use any tree on the remaining assignments. For the causal mask $S_i=\{0,\ldots,i\}$ use edges from $i$ to $i-1$ for $1\le i\le N$ and assign the diagonal positions. The same choice works for a sliding causal window containing at least the last two positions when available. The full case with $N=t=1$, $r=2$ gives the second line of Theorem~\ref{th:two}. Passing from absolute values to a reference and differences is an invertible linear change. For the lower bound one may restrict its image to a smaller product, and for the upper bound enclose it in a larger one.

\begin{proof}
Ignore inactive queries in the query dimension, leaving $s=rP$. For a lower bound restrict to a uniform product and fix the inactive inputs, then integrate. Their answers still count. For each tree choice consider the bank derivative of all the answers and the gradients of just the first output at the chosen queries. This is square of size $d$. Its determinant is generically nonzero.

Indeed use the formal test of Section~\ref{sec:formal}, setting keys and queries zero after differentiation and varying each probability row freely in the relative interior of its visible simplex. The value block acts on value changes by the probability matrix, generically invertible by taking rows near the distinct assigned positions. The gradient block acts on key changes by
\[
             \sum_{j\in S_i}p_{ij}(b_j-\bar b_i)\dot a_j ,
             \qquad b_j=(v_j)_1,\quad \bar b_i=\sum_{j\in S_i}p_{ij}b_j .
\]
The cross blocks vanish at the formal point. Take distinct $b_j$. Giving half the probability to each endpoint of the assigned edge makes a nonzero multiple of the key difference along it. Tree differences determine all relative keys. Both diagonal determinants are thus nonzero polynomials on the open probability domain, even if their limiting witnesses differ. Their product is nonzero. Return to actual inputs and choose a common point for the finitely many choices.

For any query subspace $V$, let $V_i$ be its coordinate projection to query $i$. A scalar row in that block varies only with $q_i$, so the stack for $V$ includes in its span all first-output slope rows along $V_i$. The independence just proved gives rank at least $k+\sum_{i\in T}\dim V_i$ for every tree choice $T$. Average to obtain at least
\[
                  k+(N/P)\sum_i\dim V_i\ge k+(N/P)\dim V .
\]
This is exactly the interactive test of Theorem~\ref{th:test}.
\end{proof}

Sections~\ref{sec:one} and~\ref{sec:three} prove the remaining two lines of Theorem~\ref{th:two}.

\section{One query and a weak logit}\label{sec:one}

Allow a public multiplier $0\le\tau\le1$ on the relative logit. The answer is $v+u\sigma(\tau a^\top q)$. The following constants are uniform even when the multiplier tends to zero.
\begin{proposition}\label{prop:one}
At one query,
\begin{equation}\label{eq:one}
      \cE\asymp\max\left\{ M^{-1},
          \left(\frac{\tau^2}{BM}\right)^{1/3},
          \left(\frac{\tau^5}{B^2\min(E,B)M}\right)^{1/4}\right\}.
\end{equation}
\end{proposition}
For $\tau>0$ the early allowance attaining the unrestricted order, up to bounded rounding, is
\[
             e_*=\min\{b,\max\{0,(m-2b+7\log\tau)/3\}\}.
\]
Indeed compare the last two terms. Whenever the last exceeds the second it exceeds the first as well. Reducing the allowance below $e_*$ by an amount tending to infinity increases the error over unrestricted timing by an unbounded factor. For $m=6b$ and $\tau=2^{-b/2}$ this gives $b/6$ early bits. At $\tau\le2^{-4b/7}$ the best order already holds with late replies. At $\tau=0$ only the value term remains, by direct transmission and the derivative in $v$.

\subsection{The protocol}

Put $\delta=B^{-1}$, $H=\max\{\delta,(\delta/E)^{1/2}\}$ and take $\eps$ equal to the maximum in \eqref{eq:one}. If $\eps\ge\tau\sqrt\delta$, request a center at mesh $\sqrt\delta$ and return its value to mesh $\eps$, since the query derivative is $O(\tau)$. Otherwise set
\[
                h=\max\{H,\eps/\tau\},\qquad l=\delta/h .
\]
Then $\eps/\tau\le h\le l\le1$. Pivot on a largest absolute key coordinate and write $a=\alpha(1,\beta)$ after permuting coordinates. Take $\beta=0$ for the zero key. Write $q=(x,y)$ and $z=x+\beta y$.

Preview the pivot and $\beta$ to mesh $h/l$, using $O(l/h)=O(E)$ choices. Request $y$ at mesh $l$ and $x+\widehat\beta y$ at mesh $h$, where $\widehat\beta$ is the preview. This uses $O(B)$ choices and specifies a query center $(x_0,y_0)$ with $|y-y_0|\lesssim l$ and $|D|\lesssim h$ for $D=z-z_0$ and $z_0=x_0+\beta y_0$. The answer is exactly
\[
     V+U\,I(\alpha,z_0,D),\qquad
     I(\alpha,z_0,D)=\int_0^D
       \frac{\sigma'(\tau\alpha(z_0+s))}{\sigma'(\tau\alpha z_0)}\,ds ,
\]
where $V=v+u\sigma(\tau\alpha z_0)$ and $U=u\tau\alpha\sigma'(\tau\alpha z_0)$. We have $|I|\lesssim h$, $|I_D|\lesssim1$ and $|I_\alpha|+|I_{z_0}|\lesssim\tau^2h^2$. For the last estimate the logarithmic derivative of $\sigma'$ is $-\tanh(t/2)$, of order $O(\tau)$ on the range used, with bounded derivative. Differentiating the log ratio in either parameter thus gives $O(\tau^2|s|)$.

Refine $\beta$ to mesh $\eps/(\tau l)$ and send $V,U,\alpha$ at meshes $\eps,\eps/h,\min\{1,\eps/(\tau^3h^2)\}$ respectively. The direction error contributes $O(\eps/\tau)$ in $D$ and $O(\eps/(\tau l))$ in $z_0$. The derivative estimates, $|U|\lesssim\tau$ and $h^2\le l$ give total error $O(\eps)$. Counting the direction across the two fields, the reply alphabet including the preview has size at most a constant times
\[
        \frac{\tau l}{\eps}\,\frac1\eps\,\frac{\tau h}{\eps}
              \max\{1,\tau^3h^2/\eps\}
           =\frac{\tau^2\delta}{\eps^3}\max\{1,\tau^3h^2/\eps\}.
\]
The refinement needs $O(\tau h/\eps)$ choices per preview. When $h=H$ use the last two bounds defining $\eps$. When $h=\eps/\tau$ the maximum factor is one. For bounded $e$ use $E=1$, isotropic query cells and a late pivot. For bounded $b$ take $B=E=1$, one fixed center and no request. For bounded $m$ use a constant. These changes and the reservations in Section~\ref{sec:saving} cost only fixed factors.

\subsection{The converse}

Suppose $0<\tau\le1$. Restrict once to smaller product boxes in coordinates $(x,y)$ and $(v,u,\beta,\alpha)$ with $|\alpha|,|u|,|z|$ bounded below and $z$ of constant sign for all pairs. This is possible near a generic point by the separate coordinate change. All constants below are uniform on these boxes.

\lead{Finding a long direction.}
For a query side $A$ of relative volume $z_A$, let $h_A(\beta)$ be the infimum of lengths of intervals in $x+\beta y$ containing at least fraction $1-\kappa$ of $A$, for a small fixed $\kappa<1/4$. It is measurable, for example by using open intervals with rational endpoints in the infimum. Each strip has area bounded by a constant times its width, so $h_A(\beta)\gtrsim z_A$. Any two strips of width below $h$ retaining this much mass have intersection of area $\gtrsim z_A$. For distinct directions their intersection in the plane has area at most $h^2/|\beta-\beta'|$. Thus the exceptional directions with $h_A(\beta)<h$ occupy length $O(h^2/z_A)$.

For $z_A\ge\zeta/B$ and small fixed $c_0$, the banks with $h_A(\beta)<c_0 H$ have relative measure at most $1/(2E)$. Indeed there are none if $H=\delta$ and otherwise use the length bound. Lemma~\ref{lem:early} applies, taking $\zeta<1/8$ first.

\lead{Two determinant bounds.}
At any nonexceptional bank take an arbitrary measurable subset of $A$ retaining fraction $1-\kappa$. Write
\[
        p=\sigma(\tau\alpha z),\qquad f=(p-1/2)/\tau,\qquad P=p(1-p).
\]
For the bank derivative in order $(v,u,\beta,\alpha)$ subtract half the first column from the second and divide each of the last three by $\tau$. Up to column scalings bounded above and away from zero this gives the row
\[
                              (1,f,P y,zP).
\]
The map $(x,y)\mapsto(f,P y)$ is injective with absolute Jacobian $|\alpha|P^2\asymp1$. Its retained image has area $\gtrsim z_A$, so there are three rows with a determinant on the first three original columns of magnitude $\gtrsim \tau^2 z_A$. Indeed a triangle with area at least half the supremum in a planar set bounds that set's area up to a constant by vertex replacement in barycentric coordinates.

The final coordinate, as a function of $f$, has curvature of constant sign and magnitude comparable to $\tau^2$. In fact
\[
 \frac{d^2(zP)}{df^2}
   =\frac{\tau}{\alpha}
       \left(\frac{1-2p}{p(1-p)}-2\log_{\mathrm e}\frac{p}{1-p}\right).
\]
The two terms have the same sign and the second has magnitude $2\tau|\alpha z|$. Here $\log_{\mathrm e}$ denotes the natural logarithm.

Let $D_0$ be the diameter of the retained $f$ range, so $D_0\gtrsim H$, and $l_0$ the supremum of the distance to the nearer endpoint. The range lies in two intervals of length $l_0$. Some slice at $f_0$ thus contains two transverse coordinates $P y$ separated by $\gtrsim z_A/l_0$. On the graph of $zP$ over $f$, the endpoints and a point at distance at least $l_0/2$ from both give triangle area $\gtrsim\tau^2 D_0^2 l_0$ by the second divided difference formula. Endpoints may be approximated by attained values. By signed additivity, replacing one of the three vertices by the point at $f_0$ retains at least a third of the area for some choice of vertex. Use the two rows in that slice and the other two vertices. Subtracting the slice rows factors the determinant into the transverse difference and twice this triangle area. Restoring the three column factors of $\tau$ gives a four-row determinant of magnitude $\gtrsim\tau^5 z_A H^2$.

\lead{From witnesses to error.}
For each size separately the sampled list exhibits at least a small fixed multiple of the corresponding determinant with probability at least $1/2$. Otherwise the maximal basis argument of Lemma~\ref{lem:graph} would bound all retained determinants by $j!$ times that smaller threshold on some fraction $1-\kappa$, contradicting the bounds just proved. Full span on every positive subset follows from the same determinant argument there, using its positive longitudinal diameter. Apply Lemmas~\ref{lem:early} and~\ref{lem:area} to get $\cE^3\gtrsim\tau^2\delta/M$ and $\cE^4\gtrsim\tau^5\delta H^2/M$. Together with the $v$ column this proves Proposition~\ref{prop:one}. \hfill$\square$

\section{Three queries and one invisible change}\label{sec:three}

For three planar queries with the ordinary sigmoid, recall $\delta=B^{-1/3}$ and $H=\max\{\delta,\delta^{1/2} E^{-1/4}\}$. We prove the third line of Theorem~\ref{th:two}. Three answers generically leave a one-dimensional kernel in the bank. Both the client and the server need to exploit it, even though neither knows the other's input.

\subsection{Sending an approximate null vector}

We give a code at scales
\[
          \eps\le h\le l\le1,\qquad \rho=h/l,\qquad R=\eps/h\le\rho .
\]
The target error is $O(\eps)$. The nominal alphabet sizes are
\begin{equation}\label{eq:alphabet}
             (hl)^{-3}\quad\text{for requests},\qquad
             \rho^{-2}\quad\text{early},\qquad
             h\eps^{-4}\quad\text{for all replies}.
\end{equation}

Preview the key $a$ at mesh $\rho$, giving $a_0$. Request the three queries coarsely at mesh $l$, giving $q^0$. Let $A(q,a)$ be the matrix in \eqref{eq:rows} and $A_0=A(q^0,a_0)$. The client takes a nonzero null vector $b_*$ of $A(q,a_0)$, scaling by a signed largest entry so that one coordinate is one and all are bounded by one. Include the distinguished index in the request. In this affine chart possible vectors have diameter $O(l)$ in the norm
\[
                         \norm{y}_*=\norm{A_0 y}+l\norm y .
\]
Indeed $\norm{A_0b_*}=O(l)$. A packing in the three-dimensional chart gives a net of mesh $h$ with $O((l/h)^3)$ choices by comparing volumes of balls in this norm. Take centers in the bounded feasible set, and send the index of $\tilde b$ approximating $b_*$. Only finitely many nets are needed. Pivots, null vectors and nearest choices admit measurable rules by elimination and fixed tie breaking. The coarse grid and net together give the first count in \eqref{eq:alphabet}.

For any two compatible batches $q,q'$ and any key in the preview cell,
\begin{equation}\label{eq:near}
       \norm{A(q,a)\tilde b}\lesssim h+\rho,\qquad
       \norm{(A(q,a)-A(q',a))\tilde b}\lesssim h .
\end{equation}
At $a_0$ the first estimate is $O(h)$ by the net norm and $\norm{A(q,a_0)-A_0}\lesssim l$. This applies separately to each compatible batch. Varying the key costs $O(\rho)$ for a single evaluation and $O(l\rho)$ in the difference by bounded mixed derivatives. In particular no singular value near a degenerate batch has been divided out.

\lead{A determinant bound.}
Fix one batch $q'$ in the request cell. For any bank in the preview consider the center derivative rows $J_i(q',w)$ and all differences $J_i(q,w)-J_i(q',w)$ over compatible $q$. Every four-row determinant is $O(h)$. First work with $A$ and use $\tilde b$ in place of the distinguished coordinate column direction, a change of determinant one. A nonzero determinant needs at least one difference since there are just three center rows. Difference rows are $O(l)$ and their distinguished entry is $O(h)$ by \eqref{eq:near}. A center row has distinguished entry $O(h+\rho)$. Expanding in that column gives $O(h+l\rho)=O(h)$. Restoring the factors $P_i$ expresses each difference as a scaled difference plus $O(l)$ times the corresponding center row. The fixed value-column change and multiplication of the key columns by $u$ preserve the bound, even at $u=0$.

\lead{A nonlinear final reply.}
Partition the bank within each preview into pieces of width $R$. There are $O(\rho^2 R^{-4})$ per preview since $R\le\rho$. On a piece with representative $w_0$, freeze only the difference rows at $w_0$. They change by $O(lR)\le O(h)$, so the same determinant estimate holds with the center rows evaluated at any common $w$ in the piece.

Select a basis of the frozen differences in their span of volume at least half the supremum for such bases. By replacement every frozen difference has coefficients bounded by two in this basis. Allow an empty basis. On the closure of the piece map $w$ to the three actual center answers together with the selected frozen rows applied to $w-w_0$. The resulting image occupies $O(h^{-3})$ cells of a suitable grid of width $\eps$. Indeed it lies in a fixed definable family with the linear coefficients treated as parameters. Each $j$-coordinate projection for $j<4$ has volume $O(R^j)$ by the diameter bound. The four-dimensional projections have volume $O(h R^4)$ by the determinant bound and area formula. Larger ones have zero volume. Lemma~\ref{lem:grid} now gives the claim since $R/\eps=1/h$.

Send the piece and occupied cell with an agreed representative bank. Center answers agree to $O(\eps)$ and all frozen differences applied to the change of bank are $O(\eps)$. The remainder in the Taylor expansion of each answer \emph{increment} about $w_0$ is $O(l R^2)\le O(\eps)$ by the mixed third derivatives and $lR\le h$. The client can thus evaluate at its exact queries. Multiplying by the preview count in \eqref{eq:alphabet} gives $O(R^{-4}h^{-3})=O(h\eps^{-4})$ total reply choices.

\lead{Choosing the scales.}
Take $\eps=\max\{M^{-1/3},(H/M)^{1/4},(\delta/M^3)^{1/11}\}$. For $\eps>\sqrt\delta$ request the ordinary six-dimensional grid at mesh $\sqrt\delta$ and return three center answers. Otherwise take
\[
                 h=\max\{H,\eps,(\delta\eps)^{1/3}\},\qquad l=\delta/h .
\]
Then $\delta\le h\le\sqrt\delta$, $R\le\rho$ and $\rho^{-2}\le E$. Each of the three terms in $h$ is at most $M\eps^4$ by the definition of $\eps$. This verifies \eqref{eq:alphabet}. With bounded $e$ take $E=1$ and a fixed key representative. With bounded $b$ send the whole bank. With bounded $m$ use a constant. Apply the fixed overhead convention of Section~\ref{sec:saving}.

\subsection{How the null vector moves}\label{sec:directions}

Restrict to a small product on which $A$ has row rank three, and write its null vector in the chart
\[
               b_*=(1,\beta,c_1,c_2),\qquad c=(c_1,c_2).
\]
Along query $i$ the derivative of row $A_i$ applied to the \emph{fixed} null vector is the covector with coordinates
\[
          n_i=c+(\beta s_i-s_i^{-1})a .
\]
Put $\theta_i=(n_i)_2/(n_i)_1$.

\begin{lemma}\label{lem:directions}
Inside every open product one can choose smaller boxes with compact closures on which $u$, $(n_i)_1$, $c_1$ and the minor of the last three columns of $A$ stay away from zero. Each two of the covectors $D_a\theta_i$ are independent and each has nonzero pairing with $c$, with uniform margins.
\end{lemma}
\begin{proof}
Use the formal test of Section~\ref{sec:formal}. Differentiate first, then substitute
\[
            a=0,\quad (s_1,s_2,s_3)=(1,2,3),\qquad
            Q=\begin{pmatrix}-2&0\\-3/2&1\\-4/3&1\end{pmatrix},
\]
where the rows of $Q$ are the queries. The last three columns of $A$ are independent, $\beta=0$ and $c=n_i=(1,0)$. For a key variation $(p,q)$ the differentiated equations $A b_*=0$ read
\[
    \begin{pmatrix}2&-2&0\\3&-3/2&1\\4&-4/3&1\end{pmatrix}
    \begin{pmatrix}\dot\beta\\\dot c_1\\\dot c_2\end{pmatrix}
       =\begin{pmatrix}-2p\\(-3p/2+q)/2\\(-4p/3+q)/3\end{pmatrix}.
\]
Thus $\dot c_2=(4p+5q)/7$. Subtracting $q/s_i$ gives the rows
\[
                 D_a\theta_i=(4/7,-2/7),\quad(4/7,3/14),\quad(4/7,8/21)
\]
respectively. This verifies all nonvanishings as rational tests. Return to real inputs and shrink the boxes.
\end{proof}

The three actual answers have derivative rank three there. The key part of their bank null vector is a nonzero multiple of $c$ by the column changes in \eqref{eq:rows}. In particular the value bound gives $\cE\gtrsim M^{-1/3}$.

\subsection{The early allowance}

For a query side of relative volume $z>0$, put $x=z^{1/3}$. At threshold $h>0$ use only four-row determinants in the sampling test of Section~\ref{sec:sampling}. We claim
\begin{equation}\label{eq:bad}
      \nu\{\text{bad banks}\}\lesssim h^4/x^2,\qquad
      \text{there are none if }h<c_0 x .
\end{equation}

For any fixed bounded list of bad banks, the common graph lemma gives block contractions $T_i$ at a set of batches of relative measure at least half within the side, with
\begin{equation}\label{eq:trap}
             \prod_{i=1}^3|\det T_i|\gtrsim z,\qquad
             \norm{T_i^\top n_i}\lesssim h
\end{equation}
at each listed bank. Indeed stack the three independent value rows with a derivative of the $i$th row in its query. The determinant equals the projection of this last row onto the bank null direction up to a uniformly nonzero bounded factor. On that direction, differentiating the factor $P_i$ gives zero because the row annihilates the vector, leaving the derivative along $n_i$ up to a uniformly invertible scaling. This proves the span hypothesis for Lemma~\ref{lem:graph} and gives \eqref{eq:trap} after transformation. A single bad bank already implies $|\det T_i|\lesssim h$ for every $i$, so $x\lesssim h$.

\lead{Choosing banks before the batch.}
If the bad set has positive volume, sample a large fixed number $n$ of independent banks with its normalized volume law. At a fixed batch, for each $i$ take a maximum-volume basis of the $n$ sampled vectors $n_i$ in their span. With probability at least $7/8$, simultaneously for all three indices, the vectors of all but fraction $1/6$ of bad banks for each index lie in the corresponding span with coefficients bounded by one. Indeed, for a proposed basis of size $j\le2$, condition on its draws. If its bounded combinations miss more than $1/6$ of the law, the chance of capturing all remaining samples is at most $(5/6)^{n-j}$. All sampled vectors are captured by maximality. Sum over the three indices and $O(n^2)$ proposals. Fix $n$ first, then take the query sample length in Lemma~\ref{lem:graph} large enough for that list length.

Average over the batch to fix a list for which this coverage holds on more than half the side. Intersect with the graph set to obtain one batch. Then \eqref{eq:trap} with larger constants holds at that batch for at least half the bad volume. This argument allows the contractions to depend on the list.

For each $i$ the resulting $\theta_i$ occupy an interval of length $O(h^2/|\det T_i|)$. Indeed divide $n_i$ by its first component and apply $T_i^\top$ to any two such vectors $(1,\theta_i)$. Their transformed parallelogram has area $O(h^2)$, and their original area is the absolute difference of the two slopes. For any pair $i,j$, the map $a\mapsto(\theta_i,\theta_j)$ has Jacobian bounded away from zero by Lemma~\ref{lem:directions}. Apply \eqref{eq:area} and integrate the two value parameters freely. Multiplying the three pair bounds gives
\[
        \nu\{\text{bad banks}\}^3
            \lesssim h^{12}/\left(\prod_i|\det T_i|\right)^2
            \lesssim h^{12}/z^2 .
\]
This proves \eqref{eq:bad}. For $z\ge\zeta/B$ take $h=c_1 H$ with $c_1$ small. If $H=\delta$ there are no bad banks. Otherwise the exceptional measure is at most $1/(2E)$. Applying Lemmas~\ref{lem:early} and~\ref{lem:area} gives $\cE^4\gtrsim H/M$.

\subsection{The final transcript}

Even with arbitrary feedback there is a further constraint. Fix the seeds and let $\eps$ now denote the root error on the smaller uniform product. Choose a leaf with $z\gtrsim1/B$, $V\gtrsim1/M$ and conditional root error $O(\eps)$, by Lemma~\ref{lem:early} and Markov's inequality. Put
\[
           r_0=\frac{1}{M\eps^3},\qquad h=C_0 M\eps^4=C_0\eps/r_0 .
\]
The value bound gives $r_0\lesssim1$. More than three quarters of the bank side of this leaf must be bad at threshold $h$ for large fixed $C_0$. Otherwise Lemma~\ref{lem:area} would give $\eps^4\gtrsim V h$, impossible for large $C_0$.

Choose a batch $q'$ in the query side at which at least three quarters of the bank side has predictions accurate to $O(\eps)$, by averaging. Use the three actual answers there as coordinates on the bank, completed by the first key coordinate. The inverse function theorem applies since the null key direction has first component nonzero. In these coordinates, with the answers fixed, each $\theta_i(q,a)$ varies in the fourth coordinate with derivative bounded away from zero, even with $q$ and $q'$ chosen independently in the smaller boxes. Indeed at their common center the key moves along a nonzero multiple of $c$, and Lemma~\ref{lem:directions} applies. By the inverse function theorem with parameters and continuity, we may shrink the original boxes once so this and uniform derivative bounds hold on a common larger coordinate box containing all comparison segments.

The intersection of bad and accurate banks has volume $\gtrsim V$. Its first three coordinates range over intervals of length $O(\eps)$ since the predictions at $q'$ are fixed. Thus two such banks differ by $\gtrsim V/\eps^3\gtrsim r_0$ in the last coordinate. If $\eps$ is at least a small fixed multiple of $r_0$, then $h\gtrsim1$ and $\delta\lesssim h^2/r_0$ follows. Otherwise the derivative bounds and the $O(\eps)$ variation in the first three coordinates show that these two banks have slopes separated by $\gtrsim r_0$ for each $i$ at every batch in the boxes. Their two vectors $n_i$ span a parallelogram of area $\gtrsim r_0$.

Apply \eqref{eq:trap} to the two bad banks simultaneously. Taking areas gives $|\det T_i|\lesssim h^2/r_0$ for all $i$. Consequently
\[
                  \delta\lesssim z^{1/3}\lesssim h^2/r_0
                       = C_0^2 M^3\eps^{11}.
\]
This is the remaining lower bound. All constants are independent of the seeds, so averaging the squared errors preserves the bound. Theorem~\ref{th:two} follows. \hfill$\square$

\section{Related problems and limits}\label{sec:scope}

\lead{What rank measures.}
Abelson \citep{abelson} used derivatives to lower bound information transfer for smooth distributed computation. Luo and Tsitsiklis \citep{luo} developed communication bounds for distributed algebraic computation with real messages, including two-way protocols. These are important precedents for using local structure of the target. Our cost counts binary messages for approximation. We allow arbitrary measurable message maps and obtain the derivative constraints on irregular transcript sets by sampling and volume. Geometric work on nonconcentration and affine curvature \citep{gressman,geometric} gives a related perspective on converting differential conditions into determinant estimates over sets. Our proof needs a common graph for many candidate banks, with determinant thresholds that can change with the minor size.

The dimension optimization in \eqref{eq:subspace} is closely related to shrunk subspaces in noncommutative rank \citep{iqs}. At price one the gain over $d$ is the largest difference $\dim U-\dim G(U)$. Subspace filtrations and semistability also appear in the quiver literature \citep{ios}. We use the elementary sum and intersection inequality to price a moving description of the query. The communication conclusion depends on how the minimizing spaces vary and how accurately each needs to be specified.

\lead{An endpoint from Radon estimates.}
For a class of targets the interactive lower bound at price $c/s$ follows directly from Gressman's model operator theorem \citep[Definition~4 and Theorem~2, (10)]{radon}. His earlier theorem \citep[Theorem~1]{curv} already gives the polynomial endpoint under its nondegeneracy condition and interior estimates for smooth maps. Take $0<k<d$ and retain $k$ output coordinates forming a jointly $C^\infty$ map $\phi$ near an interior point, with $\partial_w\phi$ of rank $k$ there. Assume that $w\mapsto\phi(x,w)$ and $x\mapsto\partial_w\phi(x,w)$ are Nash of uniformly bounded complexity locally, as for polynomials. On the pair space let
\[
  \pi_2(x,w)=w,\qquad \pi_1(x,w)=(x,\phi(x,w)).
\]
These are submersions with disjoint tangent kernels apart from zero. In Gressman's notation $n=d$, $n_1=s+k$ and the codimension is $k$. The bracket tensor is, up to sign,
\[
   (a,v)\longmapsto (D_v\partial_w\phi)a,\qquad
   a\in\ker\partial_w\phi,\quad v\in\R^s.
\]
Indeed, identify the quotient by the two kernels via $(v,a)\mapsto\partial_w\phi\,a$. Differentiate $\partial_w\phi\,a=0$ for a local tangent field along a constant query direction. Assume this tensor is semistable at the point, meaning that its norm stays bounded away from zero under independent determinant-one changes on both inputs and the output.

Restrict to a small product where the cutoff in (10) has constant sign and magnitude bounded below, using Lebesgue density. Measure success and leaf mass under normalized Lebesgue measure on this product, absorbing its volume into constants. For a fixed-seed transcript rectangle of query and bank volumes $u,v$, let $g$ indicate its bank side. Let $f$ indicate the $\eps$-tube in the retained output coordinates around the leaf prediction over the query side. The two supports localize the integral to the rectangle. If a fixed positive fraction succeeds to error $\eps$, (10) with $D=ds+kc$ gives
\[
 uv\lesssim v^{(s+k)c/D}(u\eps^k)^{ds/D},
 \qquad v u^{c/s}\lesssim\eps^d .
\]
To find such a rectangle, use the density floor and averaging to obtain fixed seeds with small local mean squared error. Take $\eps$ a sufficiently large constant times any positive upper bound for the protocol's root error. Discard leaves with less than half their mass successful, then leaves with $u<\delta/B$ or $v<\delta/M$. For small fixed $\delta$ positive mass remains by Lemma~\ref{lem:early}. Thus $\eps^d\gtrsim M^{-1}B^{-c/s}$, even for arbitrary interaction.

The rank test alone need not give this three-factor semistability. For $F=(w_1+xw_3,w_2)$ the query direction raises rank from two to three, yet the bracket takes values in the first output line and $\operatorname{diag}(t,t^{-1})$ contracts it as $t\downarrow0$. This separates the hypotheses of this direct application, leaving open other reductions. Our argument also handles analytic targets without the Nash hypothesis, different witnessing banks under late timing, and the constructions when the test fails.

\lead{Interaction and compression.}
Ma and Ishwar \citep{ma,ma2} study interactive function computation by block coding, including the many-message limit. Distributed functional quantization \citep{misra,sun} explains how other terminals' observations can change the precision a sensor needs. In particular, \citet[Section~VIII, Theorem~17 and Corollary~18]{misra} analyze one chatting bit and its limits for fixed-rate scalar quantizers. Here a single continuous input pair is approximated at increasing resolution with separate worst-case budgets and a restriction on the timing of replies. The high-resolution exponents concern arbitrary bit trees. In particular the one-bit example in Section~\ref{sec:branches} compares against every late-reply code in this model.

For matrix products, Ordentlich and Polyanskiy \citep{ord} study lossy matrix multiplication with compressed factors. Cai and Zhu \citep{cai} study information complexity of finite-field products under uniform inputs. Theorem~\ref{th:bilinear} concerns accuracy on fixed real boxes, a server that retains its input and one client producing all requested outputs. For attention, other costs include transfers in a memory hierarchy for exact or approximate evaluation \citep{saha,papp}, memory retained in a stream \citep{chen} and query-adaptive reading under separate storage and probe budgets \citep{bala,read}. Here an initial description of the key consumes part of the same budget as the final answer. A client can exploit it to decide what to request.

\lead{Limits.}
The constants can depend badly on dimension and the input box. A converse can use a very small open product. An input law supported on a lower-dimensional set can give different rates. We make no claim about trained-model quality, implementation speed or efficient construction of the codebooks. The price bound is a general converse. Its exactness for every price beyond pencils, and the full tradeoff for a growing early allowance and a general analytic function, remain open.

\lead{Development and verification.}
OpenAI Codex (GPT-6) contributed mathematical ideas and derivations, literature searches, manuscript preparation, formalization and test design under the author's direction. The separate verification companion contains Lean proofs for the tree mass bounds including the early factor, maximal-minor replacement, weighted prefix and recentering inequalities, submodularity and nesting of optimizing bank subspaces, and several example and scale calculations. It also has rational checks of the formal three-query witness and the attention rates in Table~\ref{tab:return}. The continuous sampling and volume arguments, analytic and definable geometry, identification of the derivative ranks, construction and error analysis of the codes, and assembly of the theorems are written proofs. The fixed-cap corollary in Section~\ref{sec:fixedcap} and the Radon comparison are also written arguments. The companion does not certify an end-to-end communication theorem.

\end{document}